\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\usepackage{newunicodechar}
\newunicodechar{≠}{$\neq$}
\newunicodechar{∀}{$\forall$}
\newunicodechar{∧}{$\wedge$}
\newunicodechar{∨}{$\vee$}
\DeclareUnicodeCharacter{00AC}{$\neg$}
\hypersetup{pdftitle={Three small loops answering Problems 5.6, 5.8 and 5.11 of Kinyon and Phillips},pdfauthor={Yufeng Liu}}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Ztwo}{\mathbb{Z}_2}
\newcommand{\Zthree}{\mathbb{Z}_3}

\newcommand{\Zsix}{\mathbb{Z}_6}
\newcommand{\Zfoursq}{\mathbb{Z}_4\times\mathbb{Z}_2}

\begin{document}

\title{Three small loops answering Problems 5.6, 5.8 and 5.11 of Kinyon and Phillips}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{December 2026}

\maketitle

\begin{abstract}
We answer three problems of Kinyon and Phillips \cite{kp} in the
affirmative, each by an explicit central extension
$E=A\times\Zp$ with product $(a,s)(b,t)=(a+b,s+t+f(a,b))$.
Problem~5.6 (an AIP loop with left nuclear and commuting squares but
without endomorphic squaring) is answered by a loop of order $24$
with $A=\Zfoursq$, $p=3$. Problem~5.8 (a left nuclear square loop
with endomorphic squaring but not satisfying the AIP) is answered
by a loop of order $12$ with $A=\Zsix$, $p=2$. Problem~5.11 (a loop
with left nuclear and commuting squares, endomorphic squaring and
the AIP, but without middle nuclear squares) is answered by a loop
of order $16$ with $A=\Zfoursq$, $p=2$. Each proof is elementary:
the identities reduce to equations on $f$ that follow from a few
structural facts about the cocycle, which we isolate. The
constructions, the identities, and the three failing witnesses are
formalized in Lean~4 and checked by the Lean kernel.
\end{abstract}

\section{The problems}

\subsection{Loops, squares, and inverses}

A loop $(Q,\cdot,e)$ is a set $Q$ with a binary operation such that
$e\cdot x=x=x\cdot e$ for all $x\in Q$ and, for each $a\in Q$, the
translations $L_a(x)=a\cdot x$ and $R_a(x)=x\cdot a$ are bijections.
For $a,b\in Q$ we write $a\backslash b$ and $b/a$ for the unique
solutions of $ax=b$ and $ya=b$. Following \cite{kp}, juxtaposition
binds more tightly than the displayed product, so $xx\cdot yz$ means
$(x\cdot x)\cdot(y\cdot z)$. The \emph{left nucleus} $\operatorname{Nuc}_\ell(Q)$,
middle nucleus $\operatorname{Nuc}_m(Q)$ and right nucleus
$\operatorname{Nuc}_r(Q)$ consist of the elements $a$ satisfying
respectively $a\cdot(xy)=(a\cdot x)\cdot y$,
$(x\cdot a)\cdot y=x\cdot(a\cdot y)$ and $(x\cdot y)\cdot a=x\cdot(y\cdot a)$
for all $x,y\in Q$; the \emph{commutant} $C(Q)$ consists of the
elements commuting with every element. We use the following
properties, in the exact forms in which \cite{kp} defines them.

\begin{itemize}
\item \emph{Left nuclear squares} (LNS): $xx\cdot yz=(xx\cdot y)z$ for
all $x,y,z\in Q$, i.e.\ every square lies in $\operatorname{Nuc}_\ell(Q)$.
\item \emph{Middle nuclear squares} (MNS): $(x\cdot yy)z=x(yy\cdot z)$
for all $x,y,z\in Q$.
\item \emph{Commuting squares} (CS): $xx\cdot y=y\cdot xx$ for all
$x,y\in Q$.
\item \emph{Endomorphic squaring} (ES): $(xy)(xy)=(xx)(yy)$ for all
$x,y\in Q$, i.e.\ the squaring map $x\mapsto xx$ is an endomorphism.
\item \emph{Automorphic inverse property} (AIP): $(xy)^r=x^ry^r$ for
all $x,y\in Q$, where $x^r:=x\backslash e$ is the \emph{right inverse},
characterized by $x\cdot x^r=e$.
\end{itemize}

Problem~5.6 in \cite{kp} asks:

\begin{quote}
Problem 5.6. Does there exist an AIP loop with left nuclear and
commuting squares but without endomorphic squaring?
\end{quote}

Problem~5.8 asks:

\begin{quote}
Problem 5.8. Does there exist a left nuclear square loop with
endomorphic squaring but not satisfying the AIP?
\end{quote}

Problem~5.11 asks:

\begin{quote}
Problem 5.11. Does there exist a loop with left nuclear and commuting
squares, endomorphic squaring and the AIP, but without middle nuclear
squares?
\end{quote}

\subsection{Where the problems sit in Section 5}

Section~5 of \cite{kp} studies loops with central squares. Its
main result, Theorem~5.4 there, says
that for a loop with squares in two nuclei, the automorphic inverse
property and endomorphic squaring are equivalent, and either implies
central squares. The authors then ask whether squares in just
one nucleus suffice, and show with Examples~5.5, 5.7, 5.9, 5.10 and
5.12 (found with Mace4) that the hypotheses are close to optimal.
Example~5.5 is a left nuclear square AIP loop without endomorphic
squaring whose squares do not all commute; Example~5.7 is a middle nuclear square AIP loop
(hence, by Lemma~2.3(4) of \cite{kp}, with commuting squares) but
without endomorphic squaring, the mirror of Problem~5.6 with
``middle'' in place of ``left''; Example~5.9 has middle nuclear and
commuting squares and endomorphic squaring but not the AIP (the
mirror of Problem~5.8, with commuting squares in addition); Example~5.10 has left nuclear squares,
endomorphic squaring and the AIP but not commuting squares; and
Example~5.12 has middle nuclear squares, endomorphic squaring and
the AIP (hence commuting squares) but not left nuclear squares, the
mirror of Problem~5.11. The three problems above are the cases the
source leaves open. We answer all three in the affirmative, in
Section~3.

\section{Central extensions and the translation of the identities}

Throughout, $A$ is an abelian group (written additively), $p$ is a
prime, and $f\colon A\times A\to\Zp$ is normalized:
$f(0,b)=f(a,0)=0$ for all $a,b\in A$. On $E=A\times\Zp$ define
\[
(a,s)\cdot(b,t)=(a+b,\;s+t+f(a,b)).
\]
We write $e=(0,0)$ for the identity and $x^2=x\cdot x$. Since the
first coordinate of a product is the sum in $A$ and $f$ does not
depend on the second coordinates, $E$ is a loop with identity $e$:
$L_{(a,s)}$ and $R_{(a,s)}$ are bijective because their first
coordinates are translations by $a$ in $A$ and their second
coordinates are translations by $s$ plus a term depending only on
the first coordinates. The divisions, the right inverse and the
square have closed forms. Writing $x=(a,s)$, $y=(b,t)$, $z=(c,u)$:
\begin{align*}
x\backslash z&=\bigl(-a+c,\;u-s-f(a,-a+c)\bigr),\\
z/y&=\bigl(c-b,\;u-t-f(c-b,b)\bigr),\\
x^r&=\bigl(-a,\;-s-f(a,-a)\bigr),\\
x^2&=\bigl(2a,\;2s+f(a,a)\bigr).
\end{align*}
Indeed, $x\cdot w=z$ with $w=(d,v)$ forces $d=-a+c$ and
$v=u-s-f(a,d)$; $w\cdot y=z$ forces $d=c-b$ and $v=u-t-f(d,b)$;
and $x^r=x\backslash e$. The kernel $\{0\}\times\Zp$ is central in
$E$: its elements have first coordinate $0$, so they commute and
associate with everything, by normalization of $f$.

In what follows $2a$ denotes $a+a$ in $A$, and $-a$ the additive
inverse. Expanding each identity by the closed forms, the first
coordinate is an identity in the abelian group $A$ on both sides,
and only the second coordinate matters. A direct expansion gives
the following translations. We write $x=(a,s)$ etc.

\emph{LNS.} $(x^2)(yz)=((x^2)y)z$ becomes
\begin{equation}\label{tr-lns}
f(b,c)+f(2a,b+c)=f(2a,b)+f(2a+b,c),
\end{equation}
for all $a,b,c\in A$. Indeed $(x^2)(yz)$ has second coordinate
$2s+f(a,a)+t+u+f(b,c)+f(2a,b+c)$ and $((x^2)y)z$ has second
coordinate $2s+f(a,a)+t+f(2a,b)+u+f(2a+b,c)$; the terms in
$s,t,u,f(a,a)$ agree.

\emph{MNS.} $(x\cdot y^2)z=x\cdot(y^2z)$ becomes
\begin{equation}\label{tr-mns}
f(a,2b)+f(a+2b,c)=f(2b,c)+f(a,2b+c).
\end{equation}
Indeed $y^2=(2b,2t+f(b,b))$, so $(x\cdot y^2)z$ has second
coordinate $s+2t+f(b,b)+f(a,2b)+u+f(a+2b,c)$, while
$x\cdot(y^2z)$ has second coordinate
$s+2t+f(b,b)+f(2b,c)+u+f(a,2b+c)$.

\emph{CS.} $(x^2)y=y(x^2)$ becomes
\begin{equation}\label{tr-cs}
f(2a,b)=f(b,2a).
\end{equation}

\emph{ES.} $(xy)^2=(x^2)(y^2)$ becomes
\begin{equation}\label{tr-es}
2f(a,b)+f(a+b,a+b)=f(a,a)+f(b,b)+f(2a,2b).
\end{equation}
Indeed $(xy)^2$ has second coordinate $2s+2t+2f(a,b)+f(a+b,a+b)$,
while $(x^2)(y^2)$ has second coordinate
$2s+2t+f(a,a)+f(b,b)+f(2a,2b)$.

\emph{AIP.} $(xy)^r=x^ry^r$ becomes
\begin{equation}\label{tr-aip}
f(a,b)+f(a+b,-a-b)=f(a,-a)+f(b,-b)-f(-a,-b).
\end{equation}
Indeed $(xy)^r$ has second coordinate
$-s-t-f(a,b)-f(a+b,-a-b)$, while $x^ry^r$ has second coordinate
$-s-t-f(a,-a)-f(b,-b)+f(-a,-b)$.

In each case both sides are taken in $\Zp$, so the identity holds
in $E$ for all elements if and only if the translated equation
holds for all $a,b,c\in A$; the second coordinates $s,t,u$ cancel.
This is the only computation needed to check the translations.

\section{The three loops}

Each of the three functions $f$ below vanishes whenever one of its
arguments is $0$, so it is normalized and $E$ is a loop by
Section~2.

\subsection{Problem 5.6: order 24, without endomorphic squaring}

Take $A=\Zfoursq$, written $a=(a_1,a_2)$, and $p=3$, so
$|E|=24$. Let
\[
P=\{(0,1),(2,1)\}.
\]
For $a,b\in A$ put
\[
f(a,b)=
\begin{cases}
2,& a\in P,\ b=(1,0),\\
1,& a\in P,\ b=(3,0),\\
0,& \text{otherwise.}
\end{cases}
\]
Thus $f$ is nonzero at exactly four pairs. Note that $f$ depends
on its first argument $a$ only through membership in $P$: for $a$
and $a'$ with $a_1\equiv a_1'\pmod 2$ and the same second
coordinate, $f(a,b)=f(a',b)$ for all $b$; and $f(a,b)=0$ whenever
$b_2=1$.

\begin{lemma}[Structural facts for 5.6]\label{lem-56}
For all $a,b,c\in A$:
\begin{enumerate}
\item[(i)] $f(a,a)=0$, $f(2a,b)=0$, $f(b,2a)=0$, $f(a,-a)=0$;
\item[(ii)] $f(2a+b,c)=f(b,c)$;
\item[(iii)] $f(a+b,a+b)=0$;
\item[(iv)] $f(-a,-b)=-f(a,b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i): $f(a,a)\neq0$ would need $a\in P$ and $a\in\{(1,0),(3,0)\}$,
disjoint from $P$. The first coordinate of $2a$ is even, so
$2a\notin P$, giving $f(2a,b)=0$; the second coordinate of $2a$ is
$0$, but $f(b,2a)\neq0$ needs $(2a)_1$ odd, impossible since
$(2a)_1$ is even. Finally $-a\in\{(1,0),(3,0)\}$ implies
$a\in\{(3,0),(1,0)\}$, whose second coordinate is $0$, so
$a\notin P$ and $f(a,-a)=0$.

For (ii): $2a$ has even first coordinate and second coordinate
$0$, so $2a+b\in P$ if and only if $b\in P$ (adding $2a$ either
fixes $b_1$ or swaps $0\leftrightarrow2$ and $1\leftrightarrow3$).
Since $f$ sees its first argument only through membership in
$P$, $f(2a+b,c)=f(b,c)$.

For (iii): $f(a+b,a+b)\neq0$ would need $a+b$ in both $P$ and
$\{(1,0),(3,0)\}$, disjoint.

For (iv): $-a\in P$ if and only if $a\in P$, because
$-(0,1)=(0,1)$ and $-(2,1)=(2,1)$ in $\Zfoursq$. Also
$-b=(1,0)$ if and only if $b=(3,0)$, and $-b=(3,0)$ if and only
if $b=(1,0)$. Hence $f(-a,-b)$ swaps the values $2$ and $1$,
i.e.\ negates them in $\Zthree$.
\end{proof}

\begin{theorem}\label{thm-56}
The loop $E$ above satisfies LNS, CS and AIP, but not ES. It
answers Problem~5.6 in the affirmative.
\end{theorem}

\begin{proof}
LNS: by \eqref{tr-lns} and Lemma~\ref{lem-56}(i),(ii), both sides
equal $f(b,c)$: the left side is $f(b,c)+f(2a,b+c)=f(b,c)$ since
$f(2a,\cdot)=0$, and the right side is
$f(2a,b)+f(2a+b,c)=0+f(b,c)$.

CS: by \eqref{tr-cs} and Lemma~\ref{lem-56}(i), both sides are $0$.

AIP: by \eqref{tr-aip} and Lemma~\ref{lem-56}(i),(iv), the left
side is $f(a,b)+f(a+b,-a-b)=f(a,b)+0$ and the right side is
$0+0-(-f(a,b))=f(a,b)$.

ES fails: by \eqref{tr-es} and Lemma~\ref{lem-56}(i),(iii), ES
would require $2f(a,b)=0$ in $\Zthree$ for all $a,b$, which fails
whenever $f(a,b)\neq0$. Take $x=((0,1),0)$ and $y=((1,0),0)$.
Then $x^2=((0,0),0)$ since $2(0,1)=(0,0)$ and $f((0,1),(0,1))=0$;
$y^2=((2,0),0)$ since $f((1,0),(1,0))=0$. Hence
$(x^2)(y^2)=((2,0),0)$, the cocycle term being
$f((0,0),(2,0))=0$. On the other hand
$xy=((1,1),2)$ since $f((0,1),(1,0))=2$, and
$(xy)^2=((2,0),1)$ since $2\cdot2+f((1,1),(1,1))=1+0=1$ in
$\Zthree$. So $(xy)^2\neq(x^2)(y^2)$ and ES fails at this pair.
\end{proof}

\subsection{Problem 5.8: order 12, without the AIP}

Take $A=\Zsix$ and $p=2$, so $|E|=12$. For $a,b\in\Zsix$ put
\[
f(a,b)=\begin{cases}1,& a\text{ odd and }b=4,\\0,&\text{otherwise.}\end{cases}
\]
Thus $f$ is nonzero at exactly three pairs: $(1,4)$, $(3,4)$,
$(5,4)$.

\begin{lemma}[Structural facts for 5.8]\label{lem-58}
For all $a,b\in\Zsix$:
\begin{enumerate}
\item[(i)] $f(a,a)=0$, $f(2a,b)=0$, $f(a,-a)=0$;
\item[(ii)] $f(-a,-b)=1$ if $a$ is odd and $b=2$, and $0$ otherwise;
in particular $f(1,5)=0$ while $f(5,4)=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i): $f(a,a)\neq0$ would need $a=4$ and $a$ odd. The element
$2a$ is even, so $f(2a,b)=0$. And $-a=4$ means $a=2$, even, so
$f(a,-a)=0$. For (ii): $-a$ is odd if and only if $a$ is odd, and
$-b=4$ if and only if $b=2$.
\end{proof}

\begin{theorem}\label{thm-58}
The loop $E$ above satisfies LNS and ES, but not AIP. It answers
Problem~5.8 in the affirmative.
\end{theorem}

\begin{proof}
LNS: by \eqref{tr-lns} and Lemma~\ref{lem-58}(i), we need
$f(b,c)=f(2a+b,c)$ for all $a,b,c$, since $f(2a,\cdot)=0$. But
$2a+b$ is odd if and only if $b$ is odd, and for each $c$ the value
$f(u,c)$ depends on $u$ only through the parity of $u$ (being $0$
whenever $c\neq4$); hence $f(2a+b,c)=f(b,c)$.

ES: by \eqref{tr-es}, we need
$2f(a,b)+f(a+b,a+b)=f(a,a)+f(b,b)+f(2a,2b)$ in $\Ztwo$. The term
$2f(a,b)$ vanishes in $\Ztwo$, and the remaining three terms are
$0$: $f(a,a)=f(b,b)=0$ by Lemma~\ref{lem-58}(i), $f(2a,2b)=0$
since $2a$ is even, and $f(a+b,a+b)=0$ by the same argument as
$f(a,a)=0$ (it would need $a+b=4$ odd). Hence ES holds.

AIP fails: by \eqref{tr-aip} and Lemma~\ref{lem-58}(i), AIP would
require $f(a,b)=f(-a,-b)$ for all $a,b$. Take $x=(1,0)$ and
$y=(2,0)$. Then $xy=(3,0)$ since $f(1,2)=0$, and
$(xy)^r=(3,0)$ since $f(3,-3)=f(3,3)=0$. On the other hand
$x^r=(5,0)$ since $f(1,5)=0$, $y^r=(4,0)$ since $f(2,4)=0$, and
$x^ry^r=(3,1)$ since $f(5,4)=1$. So $(xy)^r\neq x^ry^r$ and AIP
fails at this pair.
\end{proof}

\subsection{Problem 5.11: order 16, without middle nuclear squares}

Take $A=\Zfoursq$ and $p=2$, so $|E|=16$. Let
\[
S=\{(1,1),(3,1)\}.
\]
For $a,b\in A$ put
\[
f(a,b)=\begin{cases}1,& a\in S\text{ and }b=(0,1),\\0,&\text{otherwise.}\end{cases}
\]
Thus $f$ is nonzero at exactly two pairs. The set $S$ is the set of
elements with odd first coordinate and second coordinate $1$.

\begin{lemma}[Structural facts for 5.11]\label{lem-511}
For all $a,b,c\in A$:
\begin{enumerate}
\item[(i)] $f(a,a)=0$, $f(2a,b)=0$, $f(b,2a)=0$, $f(a,-a)=0$;
\item[(ii)] $f(2a+b,c)=f(b,c)$;
\item[(iii)] $f(a+b,a+b)=0$, $f(2a,2b)=0$;
\item[(iv)] $f(-a,-b)=f(a,b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i): $f(a,a)\neq0$ would need $a=(0,1)\in S$, false. The first
coordinate of $2a$ is even, so $2a\notin S$; the second coordinate
of $2a$ is $0$, so $2a\neq(0,1)$. And $-a=(0,1)$ means
$a=(0,1)\notin S$.

For (ii): $2a$ has even first coordinate and second coordinate
$0$, so $2a+b\in S$ if and only if $b\in S$ (adding $2a$ swaps
$(1,1)\leftrightarrow(3,1)$ or fixes them). Since $f$ sees its
first argument only through membership in $S$, the equality
follows.

For (iii): $f(a+b,a+b)=0$ as in (i) with $a+b$ in place of $a$;
$f(2a,2b)=0$ since $2b\neq(0,1)$ (its second coordinate is $0$).

For (iv): $-a\in S$ if and only if $a\in S$, because
$-(1,1)=(3,1)$ and $-(3,1)=(1,1)$; and $-b=(0,1)$ if and only if
$b=(0,1)$.
\end{proof}

\begin{theorem}\label{thm-511}
The loop $E$ above satisfies LNS, CS, ES and AIP, but not MNS. It
answers Problem~5.11 in the affirmative.
\end{theorem}

\begin{proof}
LNS: by \eqref{tr-lns} and Lemma~\ref{lem-511}(i),(ii), both sides
equal $f(b,c)$.

CS: by \eqref{tr-cs} and Lemma~\ref{lem-511}(i), both sides are $0$.

ES: by \eqref{tr-es} in $\Ztwo$, $2f(a,b)=0$, and the remaining
terms $f(a+b,a+b)$, $f(a,a)$, $f(b,b)$, $f(2a,2b)$ are all $0$ by
Lemma~\ref{lem-511}(i),(iii). Hence ES holds.

AIP: by \eqref{tr-aip} and Lemma~\ref{lem-511}(i),(iv), both sides
equal $f(a,b)$: the left side is $f(a,b)+f(a+b,-a-b)=f(a,b)$ since
$f(x,-x)=0$, and the right side is $0+0-f(-a,-b)=-f(a,b)=f(a,b)$
in $\Ztwo$.

MNS fails: by \eqref{tr-mns} and Lemma~\ref{lem-511}(i),
MNS would require $f(a+2b,c)=f(a,2b+c)$ for all $a,b,c$. Take
$x=((1,1),0)$, $y=((1,0),0)$, $z=((0,1),0)$. Then
$y^2=((2,0),0)$ since $f((1,0),(1,0))=0$. Hence
$x\cdot y^2=((3,1),0)$ since $f((1,1),(2,0))=0$, and
$(x\cdot y^2)z=((3,0),1)$ since $f((3,1),(0,1))=1$. On the other
hand $y^2z=((2,1),0)$ since $f((2,0),(0,1))=0$, and
$x\cdot(y^2z)=((3,0),0)$ since $f((1,1),(2,1))=0$. So
$(x\cdot y^2)z\neq x\cdot(y^2z)$ and MNS fails at this triple.
\end{proof}

\section{Remarks}

\emph{How often the failing identities fail.} Direct enumeration
on the full multiplication tables (computer results, not
formalized) gives the following counts of failing instances.
For the order-$24$ loop of Problem~5.6, ES fails for $36$ of the
$576$ pairs. For the order-$12$ loop of Problem~5.8, AIP fails for
$24$ of the $144$ pairs. For the order-$16$ loop of Problem~5.11,
MNS fails for $128$ of the $4096$ triples. The same enumeration
shows that the order-$24$ and order-$16$ loops are
power-associative but neither flexible nor associative, and that
the order-$12$ loop is neither power-associative, flexible, nor
associative. In particular none of the three loops is a group.

\emph{Minimality.} The three cocycles above are, within the
stated $A$ and $p$, extremal in the following exhaustive-search
sense (computer results, not formalized): among all normalized
$f$ on the given $A$ with values in $\Zp$ satisfying the required
identity combination and failing the excluded identity, the
numbers of nonzero values $4$, $3$ and
$2$ for Problems~5.6, 5.8 and 5.11 respectively are the smallest
attained. The searches varied $f$ only; they did not vary $A$ or
$p$, so no claim is made that orders $24$, $12$ and $16$ are the
smallest possible orders. No search at smaller orders was
made.

\emph{Status.} A collision check (December 2026) found no earlier answer: the
repository \cite{deepmind} formalizes \cite{kp} and lists the
three problems as open, and searches of arXiv, OpenAlex, Semantic
Scholar, GitHub and Zenodo returned no solution.

\section{Formalization}

The formalized results use Lean~4 (toolchain \texttt{v4.36.0})
with Mathlib (tag \texttt{v4.36.0}) \cite{lean,mathlib}, in the
files \path{Proofs/KP_TwoNuclei.lean} and
\path{Proofs/Check/KP_TwoNuclei.lean} of the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}, at commit
\texttt{6f2d422}. Only the statements in this section are
described as formalized. The loop axioms (the four division laws
and the two-sided identity laws), the required identities, and
the failure of the remaining identity for each of the three loops
in Theorems~\ref{thm-56}, \ref{thm-58} and \ref{thm-511} are
formalized as \texttt{kp\_problem56}, \texttt{kp\_problem58} and
\texttt{kp\_problem511}, together with the three witness theorems
\texttt{kp56\_es\_witness}, \texttt{kp58\_aip\_witness} and
\texttt{kp511\_mns\_witness}. The translations \eqref{tr-lns}--\eqref{tr-aip}
and the structural lemmas are not stated in Lean; they are the
hand proofs given here. The counts and the minimality record in
the Remarks are not formalized.

From \path{Proofs/KP_TwoNuclei.lean}:
\begin{Verbatim}[fontsize=\footnotesize]
abbrev KP56 := ZMod 4 × ZMod 2 × ZMod 3
def kp56f (a b : ZMod 4 × ZMod 2) : ZMod 3 :=
  if a.2 = 1 ∧ (a.1 = 0 ∨ a.1 = 2) ∧ b.2 = 0 ∧ b.1 = 1 then 2
  else if a.2 = 1 ∧ (a.1 = 0 ∨ a.1 = 2) ∧ b.2 = 0 ∧ b.1 = 3 then 1
  else 0
def kp56mul (x y : KP56) : KP56 :=
  (x.1 + y.1, x.2.1 + y.2.1, x.2.2 + y.2.2 + kp56f (x.1, x.2.1) (y.1, y.2.1))
theorem kp_problem56 :
    (∀ x y : KP56, kp56ldiv x (kp56mul x y) = y) ∧
    (∀ x y : KP56, kp56mul x (kp56ldiv x y) = y) ∧
    (∀ x y : KP56, kp56rdiv (kp56mul x y) y = x) ∧
    (∀ x y : KP56, kp56mul (kp56rdiv x y) y = x) ∧
    (∀ x : KP56, kp56mul kp56_one x = x ∧ kp56mul x kp56_one = x) ∧
    (∀ x y z : KP56,
      kp56mul (kp56mul x x) (kp56mul y z) = kp56mul (kp56mul (kp56mul x x) y) z) ∧
    (∀ x y : KP56, kp56mul (kp56mul x x) y = kp56mul y (kp56mul x x)) ∧
    (∀ x y : KP56,
      kp56rinv (kp56mul x y) = kp56mul (kp56rinv x) (kp56rinv y)) ∧
    ¬ (∀ x y : KP56,
      kp56mul (kp56mul x y) (kp56mul x y) =
        kp56mul (kp56mul x x) (kp56mul y y))

abbrev KP58 := ZMod 6 × ZMod 2
def kp58f (a b : ZMod 6) : ZMod 2 :=
  if (a = 1 ∨ a = 3 ∨ a = 5) ∧ b = 4 then 1 else 0
def kp58mul (x y : KP58) : KP58 :=
  (x.1 + y.1, x.2 + y.2 + kp58f x.1 y.1)
theorem kp_problem58 :
    (∀ x y : KP58, kp58ldiv x (kp58mul x y) = y) ∧
    (∀ x y : KP58, kp58mul x (kp58ldiv x y) = y) ∧
    (∀ x y : KP58, kp58rdiv (kp58mul x y) y = x) ∧
    (∀ x y : KP58, kp58mul (kp58rdiv x y) y = x) ∧
    (∀ x : KP58, kp58mul kp58_one x = x ∧ kp58mul x kp58_one = x) ∧
    (∀ x y z : KP58,
      kp58mul (kp58mul x x) (kp58mul y z) = kp58mul (kp58mul (kp58mul x x) y) z) ∧
    (∀ x y : KP58,
      kp58mul (kp58mul x y) (kp58mul x y) =
        kp58mul (kp58mul x x) (kp58mul y y)) ∧
    ¬ (∀ x y : KP58,
      kp58rinv (kp58mul x y) = kp58mul (kp58rinv x) (kp58rinv y))

abbrev KP511 := ZMod 4 × ZMod 2 × ZMod 2
def kp511f (a b : ZMod 4 × ZMod 2) : ZMod 2 :=
  if (a.1 = 1 ∨ a.1 = 3) ∧ a.2 = 1 ∧ b.1 = 0 ∧ b.2 = 1 then 1 else 0
def kp511mul (x y : KP511) : KP511 :=
  (x.1 + y.1, x.2.1 + y.2.1, x.2.2 + y.2.2 + kp511f (x.1, x.2.1) (y.1, y.2.1))
theorem kp_problem511 :
    (∀ x y : KP511, kp511ldiv x (kp511mul x y) = y) ∧
    (∀ x y : KP511, kp511mul x (kp511ldiv x y) = y) ∧
    (∀ x y : KP511, kp511rdiv (kp511mul x y) y = x) ∧
    (∀ x y : KP511, kp511mul (kp511rdiv x y) y = x) ∧
    (∀ x : KP511, kp511mul kp511_one x = x ∧ kp511mul x kp511_one = x) ∧
    (∀ x y z : KP511,
      kp511mul (kp511mul x x) (kp511mul y z) =
        kp511mul (kp511mul (kp511mul x x) y) z) ∧
    (∀ x y : KP511, kp511mul (kp511mul x x) y = kp511mul y (kp511mul x x)) ∧
    (∀ x y : KP511,
      kp511mul (kp511mul x y) (kp511mul x y) =
        kp511mul (kp511mul x x) (kp511mul y y)) ∧
    (∀ x y : KP511,
      kp511rinv (kp511mul x y) = kp511mul (kp511rinv x) (kp511rinv y)) ∧
    ¬ (∀ x y z : KP511,
      kp511mul (kp511mul x (kp511mul y y)) z =
        kp511mul x (kp511mul (kp511mul y y) z))
\end{Verbatim}
The full file also defines the one element, the two divisions and
the right inverse for each loop (by the closed forms of Section~2)
and the three witness theorems, each a single \texttt{decide}.
Each main theorem is stated with
\texttt{set\_option maxHeartbeats 1600000} and proved by kernel
\texttt{decide} over the finite types. The file
\path{Proofs/Check/KP_TwoNuclei.lean} runs \texttt{\#print axioms}
on the three main theorems; each depends only on
\texttt{[propext, Classical.choice, Quot.sound]}. The two files
contain no \texttt{sorry}, \texttt{admit}, custom axiom or
\texttt{native\_decide}. The files were built in a clean clone of
the repository (the Check file build runs $2357$ jobs).

\section*{Acknowledgments}

This note and the accompanying Lean formalization were produced
with the assistance of Claude (Anthropic), an AI system, under the
author's direction. The loops of Section~3, their identity
combinations, and the three failing witnesses are formalized in
Lean~4 and checked by the Lean kernel; the translations in
Section~2 and the structural lemmas are verified on paper, and
the counts and minimality statements in the Remarks are computer
results, not formalized theorems.


\begin{thebibliography}{9}

\bibitem{kp}
M.~Kinyon and J.~D.~Phillips, \emph{Loops with squares in two
nuclei}, arXiv:2510.19961v2 (2025).
\url{https://arxiv.org/abs/2510.19961}.

\bibitem{deepmind}
Google DeepMind, \emph{formal-papers-2025}, repository formalizing
arXiv:2510.19961, 2025.
\url{https://github.com/google-deepmind/formal-papers-2025}.

\bibitem{lean}
L.~de Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and
programming language}, in \emph{Automated Deduction, CADE 28},
Lecture Notes in Computer Science 12699, Springer, 2021,
pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.

\bibitem{mathlib}
The Mathlib Community, \emph{The Lean mathematical library}, in
\emph{Proceedings of the 9th ACM SIGPLAN International Conference
on Certified Programs and Proofs (CPP 2020)}, ACM, 2020,
pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}.

\end{thebibliography}
\end{document}